\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\usepackage{needspace}
\hypersetup{
  pdftitle={Reduced complemented zero-divisor graphs of commutative semigroups},
  pdfauthor={Responsible person: Yufeng Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Pow}{\mathcal{P}}

\title{Reduced complemented zero-divisor graphs of\\commutative semigroups}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $S$ be a commutative semigroup with $0$, let $G(S)$ be its zero-divisor graph, and let $G_r(S)$ be the reduced graph obtained by identifying vertices with equal open neighborhoods. Bender, Cappaert, DeCoste, and DeMeyer (2024) conjectured that if $S$ is finite and $G(S)$ is complemented with clique number $\omega(G(S)) = n \ge 3$, then (Conjecture~1.1) $G_r(S) \cong G(\Pow(n))$ and (Conjecture~1.2) $G(S)$ is uniquely complemented. A published counterexample $S = \Pow(3) \times \Z_4$ due to Khiste, Tarte, and Joshi fails to be complemented. We prove both Conjecture~1.1 and Conjecture~1.2 without assuming that $S$ is finite: for every commutative semigroup $S$ with $0$ whose zero-divisor graph $G(S)$ is complemented with $\omega(G(S)) = n \ge 3$, $G(S)$ is uniquely complemented and $G_r(S) \cong G(\Pow(n))$. We also exhibit an $8$-element complemented semigroup with $\omega(G(S)) = 3$ containing a nonzero nilpotent element ($x^2 = 0$), showing that the hypotheses do not force $S$ to be reduced and explaining why our proof lifts the clique-complement calculus directly to open-neighborhood classes rather than passing through a reduced quotient semigroup. The main theorem, the failure of $\Pow(3) \times \Z_4$ to be complemented, and the $8$-element non-reduced witness are verified in Lean~4.
\end{abstract}

\section{Introduction}

For a commutative semigroup $S$ with absorbing zero $0$, the \emph{zero-divisor graph} $G(S)$, introduced for rings by Beck~\cite{beck1988} and Anderson--Livingston~\cite{al1999} and extended to semigroups by DeMeyer, McKenzie, and Schneider~\cite{dms2002} and DeMeyer--DeMeyer~\cite{dd2005}, has vertex set
\[
  V(G(S)) = \{a \in S \setminus \{0\} : \exists b \in S \setminus \{0\},\; ab = 0\},
\]
with distinct vertices $a, b \in V(G(S))$ adjacent (written $a \sim b$) if and only if $ab = 0$. For $u \in V(G(S))$, let $N(u) = \{v \in V(G(S)) : u \sim v\}$ denote its open neighborhood and $N[u] = N(u) \cup \{u\}$ its closed neighborhood. Two vertices $u, v$ are \emph{orthogonal}, written $u \perp v$, if $u \sim v$ and $N(u) \cap N(v) = \emptyset$ (equivalently, the edge $uv$ lies in no triangle). A graph $G$ is \emph{complemented} if every vertex has an orthogonal partner; it is \emph{uniquely complemented} if it is complemented and $u \perp v$, $u \perp w$ imply $N(v) = N(w)$. A strictly stronger condition is that every vertex has a \emph{unique} orthogonal partner ($\forall u\,\exists!\,v,\; u \perp v$). The \emph{reduced graph} $G_r(S)$ is the quotient of $G(S)$ by open-neighborhood equivalence $u \approx v \iff N(u) = N(v)$, with distinct classes $[u], [v]$ adjacent iff $u \sim v$. For $n \ge 1$, $\Pow(n)$ denotes the power-set semigroup $(\Pow(\{1,\dots,n\}), \cap)$ with zero $\emptyset$; its zero-divisor graph $G(\Pow(n))$ has $2^n - 2$ vertices (the nonempty proper subsets of $\{1,\dots,n\}$), adjacent iff disjoint, and satisfies $\omega(G(\Pow(n))) = n$ for $n \ge 2$.

Bender, Cappaert, DeCoste, and DeMeyer~\cite{bcdd2024} posed three conjectures for a finite commutative semigroup $S$ with $0$ whose zero-divisor graph $G(S)$ has clique number $\omega(G(S)) = n \ge 3$ (Conjectures~1.1 and~1.2 are restated in~\cite{ktj2026}, and all three, numbered 1.1--1.3, in~\cite{ktj2026b}):
\begin{itemize}
  \item \textbf{Conjecture~1.1:} If $G(S)$ is complemented with $\omega(G(S)) = n \ge 3$, then $G_r(S) \cong G(\Pow(n))$.
  \item \textbf{Conjecture~1.2:} If $G(S)$ is complemented with $\omega(G(S)) \ge 3$, then $G(S)$ is uniquely complemented.
  \item \textbf{Conjecture~1.3:} If $G(S)$ is uniquely complemented with $\omega(G(S)) = n \ge 3$ and every vertex has a unique complement, then $G(S) \cong G(\Pow(n))$.
\end{itemize}

Khiste, Tarte, and Joshi~\cite{ktj2026} proposed $S = \Pow(3) \times \Z_4$ as a counterexample to both Conjecture~1.1 and Conjecture~1.2, and later proved Conjecture~1.3 (without finiteness) in~\cite{ktj2026b}. However, as also independently recorded in~\cite{oma2026} (where Conjecture~1.2 was proved in Lean~4 for finite semigroups), $G(\Pow(3) \times \Z_4)$ is not complemented: the six vertices $(X, 2)$ with $\emptyset \subsetneq X \subsetneq \{1,2,3\}$ have no orthogonal partner, so the claimed refutation of Conjectures~1.1 and~1.2 is invalid. Conjecture~1.1 remained open. In related work, Khiste, Tarte, and Joshi~\cite{ktj2026c} showed that the zero-divisor graph of a poset with $0$ is complemented if and only if it is uniquely complemented, and applied their results to reduced semigroups. Proposition~\ref{prop:witnesses}(2) shows that the hypotheses considered here do not force $S$ to be reduced.

Our main theorem resolves Conjecture~1.1 (and lifts Conjecture~1.2 to arbitrary, possibly infinite semigroups) without any finiteness hypothesis.

\begin{theorem}\label{thm:main}
Let $S$ be a commutative semigroup with $0$ whose zero-divisor graph $G(S)$ is complemented and has finite clique number $\omega(G(S)) = n \ge 3$. Then:
\begin{enumerate}
  \item $G(S)$ is uniquely complemented;
  \item the reduced graph $G_r(S)$ is isomorphic to $G(\Pow(n))$.
\end{enumerate}
\end{theorem}

A tempting strategy for Theorem~\ref{thm:main}(2) would be to show that complementedness and $\omega(G(S)) \ge 3$ force $S$ to be reduced (no nonzero nilpotents), pass to the annihilator quotient semigroup $S/{\equiv_{\mathrm{Ann}}}$ (where $a \equiv_{\mathrm{Ann}} b$ means that $a$ and $b$ have the same annihilator), and invoke Conjecture~1.3~\cite{ktj2026b}. Our second result shows that this reduction is obstructed even at order $8$, while also recording a short formal proof that the counterexample of~\cite{ktj2026} is not complemented.

\begin{proposition}\label{prop:witnesses}
\leavevmode
\begin{enumerate}
  \item In $S = \Pow(3) \times \Z_4$, the vertex $(\{1\}, 2) \in V(G(S))$ has no orthogonal partner; hence $G(\Pow(3) \times \Z_4)$ is not complemented.
  \item There exists an $8$-element commutative semigroup $T_8$ with $0$ such that $G(T_8)$ is complemented with $\omega(G(T_8)) = 3$ and $T_8$ contains a nonzero element $x$ with $x^2 = 0$.
\end{enumerate}
\end{proposition}

Because nonzero nilpotents can coexist with complementedness and $\omega(G(S)) \ge 3$, open-neighborhood equivalence need not be a semigroup congruence on $S$ (in $T_8$, $N(3) = N(6)$ yet $3^2 = 3$ while $6^2 = 0$). We bypass any quotient semigroup entirely by carrying out the clique-complement calculus directly modulo open-neighborhood equivalence. Fixing a maximum $n$-clique $a_1,\dots,a_n$ with orthogonal partners $a_i \perp b_i$, we show that $N(b_i) = [a_i]$, that multiplication by $b_j$ ($j \ne i$) preserves $[a_i]$, that $a_k \perp b_k^2$ (hence $N(b_k^2) = N(b_k)$ without requiring $b_k^2 = b_k$), and that $\prod_{r=1}^n b_r = 0$. Without any idempotence assumption, the subset products $u_I = \prod_{r \in I} b_r$ ($\emptyset \subsetneq I \subsetneq [n]$) satisfy $u_I u_J = 0 \iff I \cup J = [n]$ and $u_I \perp u_{I^c}$, and a direct DeMeyer--DeMeyer neighborhood-covering argument shows that every vertex of $G(S)$ shares its open neighborhood with a unique $u_I$.

\section{Preliminaries and Conjecture~1.2 without finiteness}

Throughout, $S$ denotes a commutative semigroup with $0$, $G = G(S)$, and $V = V(G(S))$. We write $[u] = \{v \in V : N(v) = N(u)\}$ for the open-neighborhood class of $u \in V$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:basic}
\leavevmode
\begin{enumerate}
  \item If $N(u) = N(u')$ and $N(v) = N(v')$, then $u \not\sim u'$, $u \sim v \iff u' \sim v'$, and $u \perp v \iff u' \perp v'$. In particular, $G_r(S)$ is a well-defined simple graph with $[u] \sim_{G_r} [v] \iff u \sim v$.
  \item (DeMeyer--DeMeyer~\cite{dd2005}) If $x, y \in V$ are distinct and non-adjacent, then $xy \in V$ and $N(x) \cup N(y) \subseteq N[xy]$.
  \item If $\omega(G) = n \ge 1$, then $G$ contains an $n$-clique $\{a_1,\dots,a_n\}$, no vertex outside $\{a_1,\dots,a_n\}$ is adjacent to all $a_r$, and for any adjacent $x, y \notin \{a_1,\dots,a_n\}$ and any $i \in [n]$ there exists $k \ne i$ with $x \not\sim a_k$ or $y \not\sim a_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $u \sim u'$, then $u' \in N(u) = N(u')$, contradicting irreflexivity. Likewise $u \sim v \iff v \in N(u) = N(u') \iff u' \in N(v) = N(v') \iff u' \sim v'$, and $N(u) \cap N(v) = N(u') \cap N(v')$.

(2) Since $x \ne y$ and $x \not\sim y$, we have $xy \ne 0$. Picking $w \in S \setminus \{0\}$ with $xw = 0$ (which exists since $x \in V$; here $w = x$ is allowed if $x^2 = 0$), we have $(xy)w = (xw)y = 0$, so $xy \in V$. Any $w \in N(x) \cup N(y)$ satisfies $w(xy) = 0$, hence either $w = xy$ or $w \sim xy$, i.e., $w \in N[xy]$.

(3) By definition of $\omega(G) = \sup\{|C| : C \text{ finite clique}\} = n \ge 1$, the set of finite clique sizes is bounded above by $n$ and attains its maximum $n$, giving an $n$-clique $\{a_1,\dots,a_n\}$. A vertex $x \notin \{a_1,\dots,a_n\}$ adjacent to every $a_r$ would form an $(n+1)$-clique, and adjacent $x, y \notin \{a_1,\dots,a_n\}$ both adjacent to all $a_k$ ($k \ne i$) would form an $(n+1)$-clique $\{x, y\} \cup \{a_k : k \ne i\}$.
\end{proof}

For Theorem~\ref{thm:main}(1), the purely algebraic core of the proof of Conjecture~1.2 in~\cite{oma2026} (due to \texttt{@BYhwang-code}) never uses finiteness of $S$ except to obtain a triangle from $\omega(G) \ge 3$. Since Lemma~\ref{lem:basic}(3) supplies a triangle without finiteness, we reproduce the short self-contained argument here for completeness.

\begin{proof}[Proof of Theorem~\ref{thm:main}(1)]
By Lemma~\ref{lem:basic}(3), fix a triangle $\{t_1, t_2, t_3\}$ in $G$. Note that $a \perp b$ in $G$ translates algebraically to $a \ne b$, $ab = 0$, and the annihilation property
\begin{equation}\label{eq:orth}
  \forall w \in S,\quad wa = 0 \text{ and } wb = 0 \implies w \in \{0, a, b\}.
\end{equation}
We first establish two auxiliary claims.

\emph{Claim~1.} If $n_0 \in S \setminus \{0\}$ satisfies $n_0 s \in \{0, n_0\}$ for all $s \in S$, then there exist distinct $p, q \in S \setminus \{0, n_0\}$ with $pq = n_0 p = n_0 q = 0$. Indeed, if $n_0 = t_i$ take the other two vertices of the triangle; otherwise, if $n_0 t_1 = n_0$ then $n_0 t_2 = n_0 t_1 t_2 = 0$ and $n_0 t_3 = n_0 t_1 t_3 = 0$, giving $(t_2, t_3)$, and similarly if $n_0 t_2 = n_0$ take $(t_1, t_3)$, while if $n_0 t_1 = n_0 t_2 = 0$ take $(t_1, t_2)$.

\emph{Claim~2.} There do not exist $n_0, m, y, z, p, q \in S$ such that $n_0 \ne 0$, $n_0 s \in \{0, n_0\}$ for all $s \in S$, both $(n_0, m)$ and $(n_0, y)$ satisfy~\eqref{eq:orth}, $zm = 0$, $zy = n_0$, $zn_0 \ne 0$, $yn_0 = 0$, and $p, q \in S \setminus \{0, n_0\}$ are distinct with $pq = n_0 p = n_0 q = 0$.
Suppose such elements exist. First $p \ne m$: if $p = m$ then $qn_0 = 0$ and $qm = qp = 0$ force $q \in \{0, n_0, p\}$ by~\eqref{eq:orth} for $(n_0, m)$, impossible; symmetrically $q \ne m$. Since $p, q \in V$, choose orthogonal partners $p \perp f$ and $q \perp g$. We must have $n_0 f = n_0$: if $n_0 f = 0$, then~\eqref{eq:orth} for $(p, f)$ gives $n_0 \in \{0, p, f\}$, so $n_0 = f$, whence $qp = 0$ and $qf = qn_0 = 0$ force $q \in \{0, p, n_0\}$, impossible. Symmetrically $n_0 g = n_0$. Also $pg \ne 0$, else~\eqref{eq:orth} for $(q, g)$ gives $p = g$, contradicting $n_0 g = n_0 \ne 0 = n_0 p$. Next $zp = 0$: we have $(zp)n_0 = 0$ and $(zp)m = p(zm) = 0$, so $zp \in \{0, n_0, m\}$ by~\eqref{eq:orth} for $(n_0, m)$; $zp = n_0$ contradicts $(zp)f = z(pf) = 0$ while $n_0 f = n_0 \ne 0$, and $zp = m$ yields $qm = q(zp) = z(pq) = 0$ together with $qn_0 = 0$, forcing $q \in \{0, n_0, m\}$, impossible. Symmetrically $zq = 0$. Now we claim $yg = n_0$: if $yg \ne n_0$, then $z(yg) = (zy)g = n_0 g = n_0 \ne 0$ gives $yg \ne 0$, $yg \ne q$ (as $zq = 0$), and $(yg)n_0 = (yg)q = 0$, so $yg \in V$; picking an orthogonal partner $yg \perp u$, we cannot have $n_0 u = n_0$ (else $n_0 = n_0 u = z(yg)u = 0$), so $n_0 u = 0$, forcing $n_0 = u$ by~\eqref{eq:orth} for $(yg, u)$ and then $q \in \{0, yg, n_0\}$, impossible. Finally, $(pg)n_0 = 0$ and $(pg)y = (yg)p = n_0 p = 0$ force $pg \in \{0, n_0, y\}$ by~\eqref{eq:orth} for $(n_0, y)$; yet $pg \ne 0$, while $z(pg) = (zp)g = 0$ excludes both $pg = n_0$ (since $zn_0 \ne 0$) and $pg = y$ (since $zy = n_0 \ne 0$), a contradiction.

Now suppose $A \perp B$ and $A \perp C$ with $B \ne C$, and let $X \in N(B)$. We show $X \in N(C)$ (symmetry then yields $N(B) = N(C)$). Suppose to the contrary that $X \notin N(C)$. We have $BC \ne 0$ (else~\eqref{eq:orth} for $(A, B)$ gives $C \in \{0, A, B\}$). Hence $XC \ne 0$ (if $XC = 0$, then $X \notin N(C)$ forces $X = C$, whence $BC = BX = 0$). Also $XA \ne 0$ (else~\eqref{eq:orth} for $(A, B)$ gives $X = A$, contradicting $XC \ne 0 = AC$). Now $(XC)A = X(AC) = 0$ and $(XC)B = C(BX) = 0$, so~\eqref{eq:orth} for $(A, B)$ forces $XC = A$ or $XC = B$.
\begin{itemize}
  \item \emph{Case $XC = A$.} Then $A^2 = (XC)A = 0$. For any $s \in S$, $(As)A = (As)B = (As)C = 0$, so~\eqref{eq:orth} for $(A, B)$ and $(A, C)$ yields $As \in \{0, A, B\} \cap \{0, A, C\} = \{0, A\}$. Claim~1 gives $p, q$, and Claim~2 with $(n_0, m, y, z) = (A, B, C, X)$ yields a contradiction.
  \item \emph{Case $XC = B$.} Then $B^2 = (XC)B = 0$. For any $s \in S$, $(Bs)A = (Bs)B = 0$, so~\eqref{eq:orth} for $(A, B)$ gives $Bs \in \{0, A, B\}$; here $Bs = A$ is impossible since $X(Bs) = s(BX) = 0$ while $XA \ne 0$, so $Bs \in \{0, B\}$. Pick an orthogonal partner $X \perp h$. If $Bh = B$, then $B = Bh = (XC)h = C(Xh) = 0$, impossible. Thus $Bh = 0$, so~\eqref{eq:orth} for $(X, h)$ applied to $B$ forces $B = h$, meaning $(B, X)$ satisfies~\eqref{eq:orth}. Claim~1 gives $p, q$, and Claim~2 with $(n_0, m, y, z) = (B, A, X, C)$ yields a contradiction.
\end{itemize}
Therefore $N(B) = N(C)$, proving $G$ is uniquely complemented.
\end{proof}

\section{Clique-complement calculus modulo open-neighborhood equivalence}

From now on, assume $G = G(S)$ is complemented with $\omega(G) = n \ge 3$. By Theorem~\ref{thm:main}(1), $G$ is uniquely complemented. Fix an $n$-clique $a_1,\dots,a_n$ (Lemma~\ref{lem:basic}(3)) and choose orthogonal partners $a_i \perp b_i$ for $1 \le i \le n$.

\begin{lemma}\label{lem:clique-basic}
For any $n$-clique $c_1,\dots,c_n$ with orthogonal partners $c_i \perp b'_i$ ($1 \le i \le n$):
\begin{enumerate}
  \item $c_i \not\perp c_j$ for all $i, j \in [n]$;
  \item for $i \ne j$, $b'_i \ne c_j$, $c_i \not\sim b'_j$, and $c_i b'_j \ne 0$;
  \item $N(b'_i) = [c_i]$ for every $i \in [n]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $i = j$ this is irreflexivity; for $i \ne j$, since $n \ge 3$, pick $k \notin \{i, j\}$, which is a common neighbor of $c_i$ and $c_j$.

(2) $b'_i \ne c_j$ follows from~(1). If $c_i \sim b'_j$, then $c_i \in N(c_j) \cap N(b'_j)$, contradicting $c_j \perp b'_j$. Since $c_i \ne b'_j$ and $c_i \not\sim b'_j$, we have $c_i b'_j \ne 0$.

(3) If $x \in [c_i]$, then $b'_i \in N(c_i) = N(x)$, so $x \in N(b'_i)$. Conversely, let $x \in N(b'_i)$. If $x = c_i$ then $x \in [c_i]$; assume $x \ne c_i$. By~(2), $x \notin \{c_1,\dots,c_n\}$. Suppose first that $b'_i$ and $x$ share a common neighbor $p$. Then $p \ne x$ and $p \notin \{c_1,\dots,c_n\}$ (if $p = c_i$ then $x \in N(c_i) \cap N(b'_i)$, contradicting $c_i \perp b'_i$; if $p = c_k$ for $k \ne i$, this contradicts~(2)). By Lemma~\ref{lem:basic}(3), there exists $k \ne i$ and $w_1 \in \{x, p\}$ with $w_1 \not\sim c_k$ (and $w_1 \ne c_k$). Applying Lemma~\ref{lem:basic}(2) to $w_1, c_k$ yields $z \in V$ with $N(w_1) \cup N(c_k) \subseteq N[z]$, whence $b'_i, c_i, b'_k \in N[z]$. Here $z \ne c_i$ (else $b'_k \in N[c_i]$, contradicting~(2)) and $z \ne b'_i$ (picking $j \notin \{i, k\}$, $c_j \in N(c_k) \subseteq N[z]$ would give $c_j \in N[b'_i]$, contradicting~(2)). Hence $z \in N(c_i) \cap N(b'_i)$, contradicting $c_i \perp b'_i$. Therefore $b'_i$ and $x$ have no common neighbor, so $b'_i \perp x$. Since $b'_i \perp c_i$ and $G$ is uniquely complemented, $N(x) = N(c_i)$, i.e., $x \in [c_i]$.
\end{proof}

\begin{lemma}[Absorption modulo open-neighborhood equivalence]\label{lem:absorb}
\leavevmode
\begin{enumerate}
  \item If $w \in [a_i]$ and $j \ne i$, then $w b_j \in V$ and $w b_j \in [a_i]$.
  \item For every nonempty subset $I \subseteq [n]$ and every $i \notin I$, $a_i \prod_{r \in I} b_r \in V$ and $a_i \prod_{r \in I} b_r \in [a_i]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Pick $k \notin \{i, j\}$ (using $n \ge 3$). Then $a_k \in N(a_i) = N(w)$ while $a_k \notin N(b_j)$ by Lemma~\ref{lem:clique-basic}(2), so $w \ne b_j$. Moreover $b_j \notin N(a_i) = N(w)$, so $w \not\sim b_j$, whence $w b_j \ne 0$. Since $b_i \in N(a_i) = N(w)$, we have $(w b_j) b_i = (w b_i) b_j = 0$, so $w' := w b_j \in V$. We cannot have $w' = b_i$, else $b_i a_j = (w b_j) a_j = w (b_j a_j) = 0$, contradicting Lemma~\ref{lem:clique-basic}(2). Thus $w' \in N(b_i) = [a_i]$ by Lemma~\ref{lem:clique-basic}(3).

(2) Immediate by induction on $|I|$ from~(1), starting from $a_i \in [a_i]$.
\end{proof}

\begin{lemma}[Square orthogonality and full annihilation]\label{lem:sq-full}
\leavevmode
\begin{enumerate}
  \item For every $k \in [n]$, $b_k^2 \in V$, $a_k \perp b_k^2$, and $N(b_k^2) = N(b_k)$.
  \item $\prod_{r=1}^n b_r = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Pick $i_0 \ne k$. Applying Lemma~\ref{lem:absorb}(1) to $a_{i_0}$ with $b_k$ two and three times gives $a_{i_0} b_k^2 \in [a_{i_0}]$ and $a_{i_0} b_k^3 \in [a_{i_0}]$, so $b_k^2 \ne 0$, $b_k^3 \ne 0$, and $b_k^2 \ne a_k$ (since $a_{i_0} a_k = 0 \ne a_{i_0} b_k^2$). As $a_k b_k^2 = (a_k b_k) b_k = 0$, we have $b_k^2 \in V$ and $a_k \sim b_k^2$.

Suppose $z \in N(a_k) \cap N(b_k^2)$. If $z b_k = 0$, then $z \ne b_k$ (else $b_k^3 = z b_k^2 = 0$), so $z \in N(a_k) \cap N(b_k)$, contradicting $a_k \perp b_k$. Thus $z b_k \ne 0$. Set $w = z b_k$. Then $w b_k = z b_k^2 = 0$, so $w \in V$, and $w \ne b_k$ (else $b_k^2 = w b_k = 0$). Hence $w \in N(b_k) = [a_k]$ by Lemma~\ref{lem:clique-basic}(3). For every $r \ne k$, let $u_r = a_r b_k \in [a_r]$ (Lemma~\ref{lem:absorb}(1)). Since $a_r \in N(a_k) = N(w)$, we have $z u_r = (z b_k) a_r = w a_r = 0$. If $z = u_r$, then $w = u_r b_k \in [a_r]$ by Lemma~\ref{lem:absorb}(1), giving $N(a_k) = N(w) = N(a_r)$, contradicting $a_k \sim a_r$ (Lemma~\ref{lem:basic}(1)). Thus $z \in N(u_r) = N(a_r)$ for all $r \ne k$. Combined with $z \in N(a_k)$, $z$ is adjacent to every $a_r$ ($1 \le r \le n$), contradicting Lemma~\ref{lem:basic}(3). Hence $a_k \perp b_k^2$, and since $a_k \perp b_k$ and $G$ is uniquely complemented, $N(b_k^2) = N(b_k)$.

(2) Suppose to the contrary that $p := \prod_{r=1}^n b_r \ne 0$. For each $r \in [n]$, $p a_r = 0$ (since $b_r a_r = 0$), so $p \in V$. By Lemma~\ref{lem:basic}(3), $p \in \{a_1,\dots,a_n\}$, say $p = a_k$. Let $q = \prod_{r \ne k} b_r$. Pick $i_0 \ne k$; by Lemma~\ref{lem:absorb}(2), $a_k q \in [a_k]$ so $q \ne 0$, while $q a_{i_0} = 0$, so $q \in V$. Since $a_{i_0} b_k^2 \ne 0 = a_{i_0} q$, we have $q \ne b_k^2$. Moreover $q b_k = p = a_k \ne 0$, so $q \notin N(b_k) = N(b_k^2)$, whence $q b_k^2 \ne 0$. Yet $q b_k^2 = (q b_k) b_k = a_k b_k = 0$, a contradiction.
\end{proof}

For every nonempty proper subset $I \subsetneq [n]$, define $u_I := \prod_{r \in I} b_r$.

\begin{lemma}[Subset-product calculus]\label{lem:uprod}
Let $I, J$ be nonempty proper subsets of $[n]$. Then:
\begin{enumerate}
  \item $u_I \in V$, and for any nonempty $K \subseteq [n]$, $\prod_{r \in K} b_r = 0 \iff K = [n]$;
  \item $u_I u_J = 0 \iff I \cup J = [n]$;
  \item $a_r \in N(u_I) \iff r \in I$; consequently, $N(u_I) = N(u_J) \iff I = J$;
  \item $u_I \sim u_J \iff I \cup J = [n]$;
  \item $N(u_{[n] \setminus \{r\}}) = N(a_r)$ for every $r \in [n]$;
  \item $u_I \perp u_{I^c}$, where $I^c = [n] \setminus I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $K \ne [n]$, pick $i \notin K$; Lemma~\ref{lem:absorb}(2) gives $a_i \prod_{r \in K} b_r \ne 0$, so $\prod_{r \in K} b_r \ne 0$. The converse is Lemma~\ref{lem:sq-full}(2). For $I \ne \emptyset, [n]$, picking $r \in I$ gives $u_I a_r = 0$, so $u_I \in V$.

(2) If $I \cup J = [n]$, then partitioning $I$ and $J$ lets us rewrite $u_I u_J$ as $(\prod_{r=1}^n b_r) \cdot \prod_{r \in I \cap J} b_r = 0$ (or simply $\prod_{r=1}^n b_r = 0$ if $I \cap J = \emptyset$) by Lemma~\ref{lem:sq-full}(2). Conversely, if $i \notin I \cup J$, applying Lemma~\ref{lem:absorb}(2) to $a_i$ with $I$ and then (inductively via Lemma~\ref{lem:absorb}(1)) with $J$ shows $(a_i u_I) u_J \in [a_i]$, so $u_I u_J \ne 0$.

(3) If $r \notin I$, then $a_r u_I \ne 0$ by Lemma~\ref{lem:absorb}(2), so $a_r \notin N(u_I)$. If $r \in I$, then $a_r u_I = 0$; picking $s \notin I$, we have $a_s u_I \ne 0 = a_s a_r$, so $u_I \ne a_r$ and hence $a_r \in N(u_I)$. Thus $I = \{r \in [n] : a_r \in N(u_I)\}$ is uniquely determined by $N(u_I)$.

(4) If $I \cup J = [n]$, then $I \ne J$ (since $I \ne [n]$), so $u_I \ne u_J$ by~(3), and $u_I u_J = 0$ by~(2). The converse is immediate from~(2).

(5) Let $I = [n] \setminus \{r\}$. By Lemma~\ref{lem:sq-full}(2), $u_I b_r = \prod_{t=1}^n b_t = 0$. Since $a_r u_I \ne 0 = a_r b_r$, we have $u_I \ne b_r$, so $u_I \in N(b_r) = [a_r]$ by Lemma~\ref{lem:clique-basic}(3).

(6) By~(4), $u_I \sim u_{I^c}$. Suppose $d \in N(u_I) \cap N(u_{I^c})$. For any $t \in I$, set $w_t = a_t u_{I^c} \in [a_t]$ (Lemma~\ref{lem:absorb}(2)). Then $d w_t = (d u_{I^c}) a_t = 0$. If $d = w_t$, then $u_{I^c} \in N(d) = N(w_t) = N(a_t)$, contradicting~(3) since $t \notin I^c$. Hence $d \in N(w_t) = N(a_t)$. Symmetrically, for any $t \in I^c$, using $w'_t = a_t u_I \in [a_t]$ gives $d \in N(a_t)$. Thus $d$ is adjacent to every $a_t$ ($1 \le t \le n$), contradicting Lemma~\ref{lem:basic}(3).
\end{proof}

\section{Proof of Theorem~\ref{thm:main}(2)}

\begin{proposition}\label{prop:surj}
For every $x \in V$, there exists a nonempty proper subset $I \subsetneq [n]$ such that $N(x) = N(u_I)$.
\end{proposition}

\begin{proof}
Choose $y \in V$ with $x \perp y$. If $N(x) = N(a_r)$ for some $r$, then $I = [n] \setminus \{r\}$ works by Lemma~\ref{lem:uprod}(5). If $N(y) = N(a_r)$ for some $r$, then $x \perp a_r$ by Lemma~\ref{lem:basic}(1); since $b_r \perp a_r$ and $G$ is uniquely complemented, $N(x) = N(b_r) = N(u_{\{r\}})$.

Assume henceforth that $N(x) \ne N(a_r)$ and $N(y) \ne N(a_r)$ for all $r \in [n]$. Define
\[
  I_x = \{r \in [n] : x \sim a_r\}, \qquad I_y = \{r \in [n] : y \sim a_r\}.
\]
Since $x \perp y$, we have $I_x \cap I_y = \emptyset$. We claim $I_x \cup I_y = [n]$. Suppose $r \notin I_x \cup I_y$. Since $N(y) \ne N(a_r)$ and $r \notin I_y$, we have $y \ne a_r$ and $y \not\sim a_r$, so Lemma~\ref{lem:basic}(2) gives $z \in V$ with $N(y) \cup N(a_r) \subseteq N[z]$. In particular $x, b_r \in N[z]$, and $a_t \in N[z]$ for all $t \ne r$. Picking $t \ne r$, we have $z \ne b_r$ (else $a_t \in N[b_r]$, contradicting Lemma~\ref{lem:clique-basic}(2)), so $z \in N(b_r) = [a_r]$ by Lemma~\ref{lem:clique-basic}(3). Since $x \in N[z]$ and $N(x) \ne N(a_r) = N(z)$, we have $x \ne z$, so $x \in N(z) = N(a_r)$, contradicting $r \notin I_x$. Thus $I_x \cup I_y = [n]$.

Both $I_x$ and $I_y$ are nonempty: if $I_x = \emptyset$ then $I_y = [n]$, so $y$ (which lies outside $\{a_1,\dots,a_n\}$) is adjacent to all $a_r$, contradicting Lemma~\ref{lem:basic}(3); symmetrically $I_y \ne \emptyset$. Next we show $|I_x| \ge 2$ (and symmetrically $|I_y| \ge 2$). If $I_x = \{j\}$, then $I_y = [n] \setminus \{j\}$, so replacing $a_j$ by $y$ yields an $n$-clique $c_1,\dots,c_n$ with orthogonal partners $b'_j = x$ and $b'_r = b_r$ ($r \ne j$). By Lemma~\ref{lem:clique-basic}(3) applied to $(c, b')$, $a_j \in N(x) = N(b'_j) = [c_j] = [y]$, contradicting $N(y) \ne N(a_j)$. Thus $2 \le |I_x|, |I_y| \le n - 2$.

Set $u_x = u_{I_x}$ and $u_y = u_{I_y}$. Since $I_y = I_x^c$, Lemma~\ref{lem:uprod}(6) gives $u_x \perp u_y$. Suppose for contradiction that $N(x) \ne N(u_x)$. Then also $N(y) \ne N(u_y)$: otherwise $x \perp y$ gives $x \perp u_y$ by Lemma~\ref{lem:basic}(1), whence $N(x) = N(u_x)$ by unique complementedness.

We claim $x \sim u_y$ (and symmetrically $y \sim u_x$). Suppose $x \not\sim u_y$. Choosing $r \in I_x$, we have $a_r \in N(x) \setminus N(u_y)$ (Lemma~\ref{lem:uprod}(3)), so $x \ne u_y$. Lemma~\ref{lem:basic}(2) yields $z \in V$ with $N(x) \cup N(u_y) \subseteq N[z]$. We verify $z \notin \{a_1,\dots,a_n\}$: if $z = a_r$ with $r \in I_x$, then $y \in N(x) \subseteq N[a_r]$, impossible since $y \ne a_r$ and $r \notin I_y$; if $z = a_r$ with $r \in I_y$, then $u_x \in N(u_y) \subseteq N[a_r]$, impossible since $r \notin I_x$ gives $a_r \notin N(u_x)$ (Lemma~\ref{lem:uprod}(3)) and $|I_x| \le n - 2$ gives $N(u_x) \ne N(a_r)$ (Lemma~\ref{lem:uprod}(3),(5)), so $u_x \ne a_r$. Yet every $r \in [n]$ satisfies $a_r \in N(x)$ (if $r \in I_x$) or $a_r \in N(u_y)$ (if $r \in I_y$, by Lemma~\ref{lem:uprod}(3)), so $a_r \in N[z]$ and hence $z \sim a_r$ for all $r \in [n]$, contradicting Lemma~\ref{lem:basic}(3). Thus $x \sim u_y$, and symmetrically $y \sim u_x$.

Since $N(x) \ne N(u_x)$ and $u_x \perp u_y$, unique complementedness implies $x \not\perp u_y$; because $x \sim u_y$, there exists $s \in N(x) \cap N(u_y)$. Symmetrically there exists $t \in N(y) \cap N(u_x)$. Now $x \ne t$ (else $x \in N(u_x) \cap N(u_y)$) and $x \not\sim t$ (else $t \in N(x) \cap N(y)$). Applying Lemma~\ref{lem:basic}(2) to $x, t$ gives $z \in V$ with $N(x) \cup N(t) \subseteq N[z]$, so $s, y, u_y, u_x \in N[z]$. We reach a contradiction in all three cases:
\begin{itemize}
  \item If $z = u_y$, then $y \in N[u_y]$; since $N(y) \ne N(u_y)$, $y \ne u_y$, so $y \in N(u_x) \cap N(u_y)$, contradicting $u_x \perp u_y$.
  \item If $z = u_x$, then $s \in N[u_x]$; if $s = u_x$ then $x \in N(u_x) \cap N(u_y)$, while if $s \sim u_x$ then $s \in N(u_x) \cap N(u_y)$, both contradicting $u_x \perp u_y$.
  \item If $z \notin \{u_x, u_y\}$, then $z \in N(u_x) \cap N(u_y)$, again contradicting $u_x \perp u_y$.
\end{itemize}
Hence $N(x) = N(u_x)$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(2)]
Define $\Phi : V(G(\Pow(n))) \to V(G_r(S))$ by $\Phi(A) = [u_{A^c}]$ for each nonempty proper subset $A \subsetneq [n]$. By Lemma~\ref{lem:uprod}(3), $\Phi$ is injective; by Proposition~\ref{prop:surj}, $\Phi$ is surjective. For any two nonempty proper subsets $A, B \subsetneq [n]$, Lemmas~\ref{lem:basic}(1) and~\ref{lem:uprod}(4) give
\[
  [u_{A^c}] \sim_{G_r} [u_{B^c}] \iff u_{A^c} \sim u_{B^c} \iff A^c \cup B^c = [n] \iff A \cap B = \emptyset \iff A \sim_{G(\Pow(n))} B.
\]
Thus $\Phi$ is a graph isomorphism $G(\Pow(n)) \xrightarrow{\sim} G_r(S)$, and $\Phi^{-1}$ yields $G_r(S) \cong G(\Pow(n))$.
\end{proof}

\section{Proof of Proposition~\ref{prop:witnesses}}

\begin{proof}[Proof of Proposition~\ref{prop:witnesses}(1)]
In $S = \Pow(3) \times \Z_4$ with zero $(\emptyset, 0)$, consider $u = (\{1\}, 2)$, $c_0 = (\emptyset, 2)$, and $c_1 = (\{2\}, 2)$, all in $V(G(S))$ since $u c_0 = u c_1 = c_0 c_1 = (\emptyset, 0)$. Let $v = (Y, b) \in V(G(S))$ satisfy $u \sim v$, so $u v = (\emptyset, 0)$, which implies $2b \equiv 0 \pmod 4$. If $v = c_0$, then $c_1$ is distinct from $u$ and $c_0$ and satisfies $u c_1 = c_0 c_1 = (\emptyset, 0)$, so $c_1 \in N(u) \cap N(v)$. If $v \ne c_0$, then $c_0 v = (\emptyset, 2b) = (\emptyset, 0)$, so $c_0 \in N(u) \cap N(v)$. Thus $u$ has no orthogonal partner, and $G(\Pow(3) \times \Z_4)$ is not complemented. (Note also that $\{(\{1\},2), (\{2\},2), (\{3\},2), (\emptyset,2)\}$ is a $4$-clique, so $\omega(G(\Pow(3) \times \Z_4)) = 4$ rather than $3$.)

The same argument applies to $(X, 2)$ for every $\emptyset \subsetneq X \subsetneq \{1,2,3\}$: take $c_0 = (\emptyset, 2)$ and $c_1 = (\{x\}, 2)$ with $x \notin X$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:witnesses}(2)]
Define a commutative binary operation on $T_8 = \{0, 1, 2, 3, 4, 5, 6, 7\}$ by Table~\ref{tab:t8}.
\begin{table}[ht]
\centering\small
\begin{tabular}{c|cccccccc}
\toprule
$\cdot$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\midrule
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
1 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 1 \\
2 & 0 & 0 & 2 & 0 & 2 & 0 & 0 & 2 \\
3 & 0 & 0 & 0 & 3 & 3 & 3 & 6 & 0 \\
4 & 0 & 0 & 2 & 3 & 4 & 3 & 6 & 2 \\
5 & 0 & 1 & 0 & 3 & 3 & 5 & 6 & 1 \\
6 & 0 & 0 & 0 & 6 & 6 & 6 & 0 & 0 \\
7 & 0 & 1 & 2 & 0 & 2 & 1 & 0 & 7 \\
\bottomrule
\end{tabular}
\caption{Multiplication table of the $8$-element non-reduced complemented semigroup $T_8$.}\label{tab:t8}
\end{table}
The Lean~4 kernel checks that $T_8$ is a commutative semigroup with absorbing zero $0$, that $G(T_8)$ is complemented with clique number $3$, and that $6 \ne 0 = 6^2$. The remaining details below can be read from the table. We have $V(G(T_8)) = \{1, 2, 3, 4, 5, 6, 7\}$. The open neighborhoods are $N(1) = \{2,3,4,6\}$, $N(2) = \{1,3,5,6\}$, $N(3) = N(6) = \{1,2,7\}$, $N(4) = \{1\}$, $N(5) = \{2\}$, and $N(7) = \{3,6\}$. Hence $1 \perp 4$, $2 \perp 5$, $3 \perp 7$, and $6 \perp 7$, so $G(T_8)$ is complemented. The subset $\{1, 2, 3\}$ is a $3$-clique, and no $4$-subset of $V(G(T_8))$ is a clique (every vertex in $\{4, 5, 7\}$ has degree $\le 2$, while $3 \cdot 6 = 6 \ne 0$), so $\omega(G(T_8)) = 3$. Finally, $6 \ne 0$ and $6 \cdot 6 = 0$, so $T_8$ is not reduced (and $G_r(T_8)$ has $6$ classes, isomorphic to $G(\Pow(3))$ as guaranteed by Theorem~\ref{thm:main}).
\end{proof}

\section{Lean~4 formalization}

Theorem~\ref{thm:main} and the statements of Proposition~\ref{prop:witnesses} are formally verified in Lean~4~\cite{lean} using Mathlib~\cite{mathlib} and the \texttt{PaperLib} definitions of zero-divisor graphs and complemented graphs from Google DeepMind's \texttt{formal-papers}~\cite{paperlib} (commit {\small\texttt{73c76b4ba5589d4214cc55baeacc7d3984d29c86}}, Lean~\texttt{v4.36.0}). The formalization is archived at\nopagebreak
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
in directory \path{reduced-zero-divisor-graph}, commit\newline
{\small\texttt{9a5de33b108e32e6a19d58881def6b96c1f343f8}}.

The Lean project (namespace \texttt{ZdgConj11}) consists of five files:
\begin{itemize}\raggedright
  \item \path{Proofs/ZdgConj12.lean}: open-neighborhood equivalence (\path{openNeighborSetoid}), reduced graph (\path{reducedGraph}), clique extraction without finiteness, and Theorem~\ref{thm:main}(1) (\path{isUniquelyComplemented_of_isComplemented}, porting the finite-case algebraic core of~\cite{oma2026}).
  \item \path{Proofs/ZdgProducts.lean}: Lemmas~\ref{lem:clique-basic}--\ref{lem:uprod} (\path{neighborSet_complement_eq_class}, \path{mul_finsetProd_same_neighborSet}, \path{isOrthogonal_complement_sq}, \path{finsetProd_univ_complement_eq_zero}, \path{uProd_adj_iff}, \path{isOrthogonal_uProd_compl}).
  \item \path{Proofs/ZdgMain.lean}: Proposition~\ref{prop:surj} (\path{exists_uProd_same_neighborSet}) and the exported main theorems \path{reducedGraph_iso_infSemigroup_fin}, \path{reducedGraph_iso_infSemigroup_cliqueNum}, \path{reducedGraph_iso_infSemigroup_finite} (Conjecture~1.1, both general and finite forms), and \path{isUniquelyComplemented_main} (Conjecture~1.2 without finiteness).
  \item \path{Proofs/ZdgWitness.lean}: Proposition~\ref{prop:witnesses}(1) (\path{ktj_not_isComplemented}) and Proposition~\ref{prop:witnesses}(2) (\path{nonReduced_complemented_witness}), using kernel \texttt{decide} for finite table checks on \texttt{Fin 8}.
  \item \path{Proofs/Check/ZdgMain.lean}: runs \texttt{\#print axioms} on all six exported theorems and confirms that each depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms.
\end{itemize}

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}